\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\smin}{\sigma_{\min}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}

\title{When Are All Saddles of the Predictive Coding Energy Strict?}
\hypersetup{pdftitle={When Are All Saddles of the Predictive Coding Energy Strict?},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Predictive coding trains a neural network in two steps. The hidden activities relax until an energy is minimal, and then the weights follow the gradient of this equilibrated energy $F$. For deep linear networks it has been conjectured that all saddles of $F$ are strict, which means that the Hessian has a negative eigenvalue at each of them. We describe all critical points of $F$ for every depth, all widths and all data, and we settle the conjecture:
\begin{itemize}[leftmargin=1.5em]
\item For almost all data sets, and whenever the targets are a linear function of the inputs, every critical point is a global minimum or a strict saddle.
\item For some special data sets the conjecture does not hold. Then $F$ has non-strict saddles, and it has local minima that are not global. We give the exact condition on the data and the widths.
\item The infimum of $F$ is $\frac12\sum_{i>k}\sigma_i^2$, where $k$ is the width of the last hidden layer and $\sigma_1\ge\sigma_2\ge\dots$ are the singular values of the target matrix. It does not depend on the inputs. If there are more samples than input dimensions, then for almost all data it is not attained, and $F$ has no local minimum at all.
\end{itemize}
The characterization of the critical points of the energy in weights and activities, and the non-strict saddle and the local minima of the smallest example, are also proved in Lean~4.
\end{abstract}

\section{Introduction}

A linear network with $L\ge2$ weight matrices $W_l\in\R^{n_l\times n_{l-1}}$ maps the inputs $X\in\R^{n_0\times N}$ of $N$ samples to the outputs $W_L\cdots W_1X$. In \emph{predictive coding} the hidden activities $Z_1,\dots,Z_{L-1}$, $Z_l\in\R^{n_l\times N}$, are free variables. With the inputs $Z_0=X$ and the targets $Z_L=Y\in\R^{n_L\times N}$ fixed, the energy is the sum of the squared prediction errors of all layers,
\[
E(W,Z)=\tfrac12\sum_{l=1}^L|Z_l-W_lZ_{l-1}|^2,\qquad F(W)=\min_ZE(W,Z),
\]
where $|\cdot|$ is the Frobenius norm. The activities relax to the minimizer first, and then the weights follow the gradient of the \emph{equilibrated energy} $F$. There are no biases, no regularization and unit precisions.

The squared error of a deep linear network has no local minima that are not global, but with two or more hidden layers it has saddles at which the Hessian is positive semidefinite, for example at the origin~\cite{Ka}. Gradient methods can stay near such a point for a long time. We call a critical point a \emph{strict saddle} if the Hessian has a negative eigenvalue there, and a \emph{non-strict saddle} if the Hessian is positive semidefinite and the point is not a local minimum.

In~\cite{In} it was shown for every depth that the origin is a strict saddle of $F$, and so is every other critical point with $W_L=0$ and $W_{L-1}\cdots W_1=0$. Based on this and on experiments it was conjectured there that all saddles of $F$ are strict. For three square layers and standard basis inputs a proof was given in~\cite{Sh}, which asks about larger depth, narrower layers and general data. We answer these questions.

Write $k=n_{L-1}$ for the width of the last hidden layer, $T\subset\R^N$ for the row space of $X$, and $\sigma_1\ge\sigma_2\ge\dots$ for the singular values of $Y$, with $\sigma_i=0$ for $i>\rank Y$.

\begin{theorem}[critical points]\label{crit}
Let $Z=W_{L-1}\cdots W_1X$ and $R=Y-W_LZ$. Then $W$ is critical for $F$ if and only if $RZ\tp=0$ and $W_L\tp R=0$. In this case the minimizing activities are $W_l\cdots W_1X$ for $l<L$, all hidden errors vanish, and $F(W)=\frac12|R|^2$.
\end{theorem}

\begin{theorem}[all saddles are strict]\label{ae}
In each of the following cases, for all depths $L\ge2$ and all widths, every critical point of $F$ is a global minimum or a strict saddle:
\begin{enumerate}[(a)]
\item $Y=CX$ for some matrix $C$; in particular if $X$ has rank $N$;
\item for all $(X,Y)$ outside a set of Lebesgue measure zero, for each choice of $n_0$, $n_L$ and $N$.
\end{enumerate}
If $N>n_0$, then for almost all $(X,Y)$ every critical point is a strict saddle, $F$ has no local minimum, and its infimum is not attained.
\end{theorem}

Case (a) contains standard basis inputs, $X=I$, for every $Y$, and targets that come from a linear map without noise.

To state the exact condition, call a subspace $S\subset\R^N$ \emph{invariant} if $Y\tp YS\subset S$. Equivalently, $S$ is spanned by right singular vectors of $Y$, with singular value $0$ allowed. For an invariant $S\ne0$ let $\smin(S)$ be the minimum of $|Yv|$ over unit vectors $v\in S$. We call $S$ \emph{leading} if $|Yd|\le\smin(S)$ for all unit vectors $d\in S^\perp$. An invariant subspace $S\subset T$ of dimension $k$ is a \emph{trap} if it is not leading and
\begin{equation}\label{trap}
|Yd|\le\smin(S)\ \text{ for all unit vectors }d\in T\cap S^\perp,\quad\text{with equality only if }Y\tp Yd=\smin(S)^2d .
\end{equation}
So in a trap a better direction than those in $S$ exists, but it is not visible within the row space of the inputs.

\begin{theorem}[exact condition]\label{exact}
\begin{enumerate}[(a)]
\item If $n_l<k$ for some $l<L$, or if there is no trap, then every critical point of $F$ is a global minimum or a strict saddle.
\item If $n_l\ge k$ for all $l<L$ and there is a trap, then $F$ has local minima that are not global, and it has non-strict saddles.
\end{enumerate}
\end{theorem}

The smallest example has one input, one hidden unit, one output and two samples.

\begin{example}\label{small}
Let $L=2$, all widths $1$, $N=2$, $X=(1,0)$ and $Y=(0,1)$. Then
\[
F(W)=\frac{1+W_1^2W_2^2}{2(1+W_2^2)},\qquad\inf F=0 .
\]
All points $(W_1,W_2)=(m,0)$ with $m\ge0$ are critical with $F=\frac12$. For $m<1$ the point is a strict saddle, for $m=1$ it is a non-strict saddle, and for $m>1$ it is a local minimum that is not global. This is visible from $F-\frac12=\dfrac{(W_1^2-1)W_2^2}{2(1+W_2^2)}$.
\end{example}

The reason for the local minima is the cost of a change of the hidden activities. To fit the second sample, the hidden unit has to be active on a sample with input $0$. This costs energy in the hidden layer, and the cost in terms of the output grows with $m$, since the output weight has to be small where the hidden activity is large.

\paragraph{Related work.} The model and the conjecture are from~\cite{In}, which also proves that the critical points with $W_L=0$ and $W_{L-1}\cdots W_1=0$ are strict saddles. For three square layers and $X=I$ it was proved in~\cite{Sh} that all critical points that do not fit the targets are strict saddles; the identities $RZ\tp=0$ and $W_L\tp R=0$ at critical points appear there for this case. The landscape of the squared error of deep linear networks is described in~\cite{Ka}. To our knowledge the results of this paper are new, except for the special cases named here.

\paragraph{Scope.} The special data sets have measure zero, so for almost all data there is no trap. Theorem~\ref{exact} shows that some condition on the data is needed. The results are about critical points of $F$ for linear networks. They say nothing about the time to escape a saddle, about nonlinear networks, or about training with activities that have not reached equilibrium.

\section{Critical points and the infimum}

For fixed $W$ the energy $E$ is a quadratic function of $Z$. Its quadratic part vanishes only if $Z_1=0$, then $Z_2=W_2Z_1=0$, and so on. So $E$ is strictly convex in $Z$, the minimizer $Z^*(W)$ is unique and smooth in $W$, and $F$ is smooth. Put $\eps_l=Z_l-W_lZ_{l-1}$.

\begin{lemma}\label{schur}
$W$ is critical for $F$ if and only if $(W,Z^*(W))$ is critical for $E$. At such a point the second-order form of $F$ in a direction $V$ is the minimum over $U$ of the second-order form of $E$ in the direction $(V,U)$.
\end{lemma}
\begin{proof}
The Hessian of $E$ in $Z$ is invertible, and the Hessian of $F$ is the Schur complement of it in the Hessian of $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{crit}]
The equilibrium conditions are $\eps_l=W_{l+1}\tp\eps_{l+1}$ for $1\le l\le L-1$, and the conditions for the weights are $\eps_lZ_{l-1}\tp=0$ for $1\le l\le L$. Insert $Z_{L-1}=W_{L-1}Z_{L-2}+\eps_{L-1}$ into $\eps_LZ_{L-1}\tp=0$ and multiply by $W_L\tp$ from the left. Since $W_L\tp\eps_L=\eps_{L-1}$, this gives
\[
\eps_{L-1}Z_{L-2}\tp W_{L-1}\tp+\eps_{L-1}\eps_{L-1}\tp=0 .
\]
The first term vanishes, so $\eps_{L-1}=0$, and then $\eps_l=0$ for all $l<L$. Hence $Z_{L-1}=Z$ and $\eps_L=R$, and the remaining conditions are $RZ\tp=0$ and $W_L\tp R=0$. Conversely, if both hold, then the activities $W_l\cdots W_1X$ with $\eps_L=R$ satisfy all conditions.
\end{proof}

\begin{lemma}[infimum]\label{inf}
$\inf F=\frac12\sum_{i>k}\sigma_i^2$, for every $X$ and all widths.
\end{lemma}
\begin{proof}
We have $E\ge\frac12|Y-W_LZ_{L-1}|^2$, and $W_LZ_{L-1}$ has rank at most $k$. So the lower bound is the theorem on best low-rank approximation. For the upper bound let $BC$ be a best approximation of $Y$ of rank at most $k$, with $C\in\R^{k\times N}$. Take $W_L=B/t$, $Z_{L-1}=tC$, and all other weights and hidden activities $0$. Then $F\le\frac12|Y-BC|^2+\frac12t^2|C|^2$. Let $t\to0$.
\end{proof}

So $F$ can be far below the least squared error of a linear map from $X$ to $Y$. The infimum is approached with small activities in the last hidden layer and large output weights.

Write $A=Y\tp Y$, let $P_U$ be the orthogonal projection onto $U$, and let $Z^+$ be the pseudoinverse of $Z$.

\begin{lemma}\label{inv}
Let $W$ be critical and let $S$ be the row space of $Z$. Then $W_LZ=YP_S$, $R=Y(I-P_S)$ and $S\subset T$. If $\rank Z=k$, then $W_L=YZ^+$ and $S$ is invariant. Conversely, if $Z$ has rank $k$ and its row space is invariant, then $W_L=YZ^+$ gives a critical point.
\end{lemma}
\begin{proof}
$RZ\tp=0$ means $RP_S=0$, and $W_LZP_S=W_LZ$, so $W_LZ=YP_S$. If $\rank Z=k$, then $ZZ^+=I$ and $W_L=YZ^+$. From $W_L\tp R=0$ we get $P_SY\tp R=Z\tp W_L\tp R=0$, that is $P_SA(I-P_S)=0$. Since $A$ is symmetric, $S$ is invariant. For the converse let $S$ be invariant and $W_L=YZ^+$. Then $W_LZ=YP_S$, so $RZ\tp=Y(I-P_S)Z\tp=0$, and $Z\tp W_L\tp R=P_SA(I-P_S)=0$. Since $Z\tp$ is injective, $W_L\tp R=0$.
\end{proof}

\section{The sign of the Hessian}

At a critical point consider $W+tV$ and $Z^*+tU$ with $U_0=0$ and $U_L=0$. Then $\eps_l(t)=\eps_l+ta_l-t^2V_lU_{l-1}$ with $a_l=U_l-V_lZ^*_{l-1}-W_lU_{l-1}$. The hidden errors vanish, so the coefficient of $t^2$ in $E$ is
\begin{equation}\label{Q}
Q(V,U)=\tfrac12\sum_{l=1}^L|a_l|^2-\ip R{V_LU_{L-1}},\qquad a_L=-(V_LZ+W_LU_{L-1}) .
\end{equation}

\begin{theorem}[rank below $k$]\label{low}
Every critical point with $\rank Z<k$ is a strict saddle, or it satisfies $R=0$ and is a global minimum with $F=0$.
\end{theorem}
\begin{proof}
Let $R\ne0$. Take a unit vector $v$ with $v\tp Z=0$, and unit vectors $u,d$ with $u\tp Rd>0$. Let $U_{L-1}=vd\tp$, $V_L=s\,uv\tp$, and let all other directions be $0$. Then $V_LZ=0$ and $Q=\frac12+\frac12|W_Lv|^2-s\,u\tp Rd$, which is negative for large $s$. By Lemma~\ref{schur} the Hessian of $F$ has a negative eigenvalue.
\end{proof}

\begin{theorem}[rank $k$]\label{full}
Let $W$ be critical with $\rank Z=k$ and row space $S$. Let $A_l=W_{L-1}\cdots W_{l+1}$ for $1\le l\le L-1$, with $A_{L-1}=I$, let $K=\sum_{l=1}^{L-1}A_lA_l\tp$, and let $G=P_SZ\tp K^{-1}ZP_S$, which is a positive definite form on $S$. The Hessian of $F$ is positive semidefinite if and only if the operator
\begin{equation}\label{M}
M=A|_S\otimes I+G\otimes P_{T^\perp}-I\otimes A|_{S^\perp}\qquad\text{on }S\otimes S^\perp
\end{equation}
is positive semidefinite.
\end{theorem}
Here $T^\perp\subset S^\perp$, and $S\otimes S^\perp$ is the space of the $N\times N$ matrices with column space in $S$ and row space in $S^\perp$.
\begin{proof}
Write $U=U_{L-1}$ and split its rows along $S$, $T\cap S^\perp$ and $T^\perp$, so $U=U_S+U_1+U_2$.

\emph{Hidden cost.} For given $U$ we minimize $\frac12\sum_{l<L}|a_l|^2$ over $V_1,\dots,V_{L-1}$ and $U_1,\dots,U_{L-2}$. The rows of $V_lZ^*_{l-1}$ lie in $T$. Unrolling $U_l=W_lU_{l-1}+V_lZ^*_{l-1}+a_l$ gives $U=\sum_{l<L}A_l(V_lZ^*_{l-1}+a_l)$. On $T^\perp$ this reads $U_2=\sum_{l<L}A_la_lP_{T^\perp}$, and the least cost of this is $\frac12\tr(U_2\tp K^{-1}U_2)$. On $T$ the cost $0$ is possible: $Z=A_1W_1X$ has rank $k$, so $A_1$ is onto $\R^k$, and $U_l=W_l\cdots W_2V_1X$ with a suitable $V_1$ gives every matrix with rows in $T$. The constraint is linear, and $|a_l|^2\ge|a_lP_{T^\perp}|^2$. So both solutions can be added, and the least hidden cost is $\frac12\tr(U_2\tp K^{-1}U_2)$.

\emph{Output.} Put $U'=U_1+U_2$ and $H=V_LZ+W_LU_S$. The rows of $H$ lie in $S$ and those of $W_LU'$ in $S^\perp$, so $|a_L|^2=|H|^2+|W_LU'|^2$. For each $U_S$ the map $V_L\mapsto H$ is a bijection onto the matrices with rows in $S$, and $V_L=(H-W_LU_S)Z^+$. Since $RP_S=0$ and $W_L\tp R=0$,
\[
\ip R{V_LU}=\ip R{V_LU'}=\ip R{HZ^+U'} .
\]
Let $B=Z^+U'$. Every matrix in $S\otimes S^\perp$ occurs as $B$, since $Z^+$ maps $\R^k$ bijectively to $S$. Moreover $U'=ZB$ and $W_LU'=YB$. So
\[
\min Q=\min_H\Bigl(\tfrac12|H|^2-\ip R{HB}\Bigr)+\tfrac12|YB|^2+\tfrac12\tr\bigl((ZBP_{T^\perp})\tp K^{-1}ZBP_{T^\perp}\bigr).
\]
The minimum over $H$ is attained at $H=RB\tp$, whose rows lie in $S$. It is $-\frac12|RB\tp|^2=-\frac12|YB\tp|^2$, since the rows of $B$ lie in $S^\perp$, where $R=Y$. So $\min Q=\frac12\ip B{MB}$.
\end{proof}

\begin{corollary}\label{cor}
Let $W$ be critical with $\rank Z=k$ and row space $S$.
\begin{enumerate}[(a)]
\item If $S$ is leading, $W$ is a global minimum.
\item If $|Yd|>\smin(S)$ for some unit vector $d\in T\cap S^\perp$, then $W$ is a strict saddle.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) For a leading $S$ of dimension $k$ we have $F(W)=\frac12|Y(I-P_S)|^2=\frac12\sum_{i>k}\sigma_i^2$, which is $\inf F$ by Lemma~\ref{inf}. (b) Take $B=vd\tp$ with a unit vector $v\in S$ such that $|Yv|=\smin(S)$. Then $\ip B{MB}=\smin(S)^2-|Yd|^2<0$.
\end{proof}

\section{Almost all data: proof of Theorem~\ref{ae}}

Critical points with $\rank Z<k$ are covered by Theorem~\ref{low}. Let $\rank Z=k$ with row space $S$.

(a) The rows of $Y$ lie in $T$, so $Y$ vanishes on $T^\perp$. Suppose that $S$ is not leading. Then $|Yd|>\smin(S)$ for some unit vector $d\in S^\perp$. Let $d_1=P_Td$. Then $Yd_1=Yd\ne0$ and $0<|d_1|\le1$. Also $d_1\in S^\perp$, because $d$ and $P_{T^\perp}d$ are orthogonal to $S\subset T$. So $d_1/|d_1|$ satisfies the condition in Corollary~\ref{cor}(b), and $W$ is a strict saddle. If $S$ is leading, $W$ is a global minimum.

(b) If $N\le n_0$, almost every $X$ has rank $N$, and (a) applies. Let $N>n_0$. For almost every $Y$ the positive singular values are distinct, so there are finitely many lines of right singular vectors with positive singular value. For almost every $X$ the space $T$, which is spanned by $n_0<N$ vectors, contains none of these lines, and $YX\tp\ne0$. Now $S\subset T$ is invariant, so it is spanned by right singular vectors of $Y$. All of them have singular value $0$, and $YP_S=0$. Hence $\smin(S)=0$. Since $YX\tp\ne0$, there is $x\in T$ with $Yx\ne0$. Then $d=(I-P_S)x\in T\cap S^\perp$ has $Yd=Yx\ne0$, and by Corollary~\ref{cor}(b) $W$ is a strict saddle.

For the last statement let $N>n_0$. The only critical points that are left are those with $R=0$ in Theorem~\ref{low}. Then $Y=W_LZ$ has its rows in $T$, which is false for almost all $(X,Y)$. So for almost all data every critical point is a strict saddle. A local minimum would be a critical point that is not a strict saddle, so there is none, and the infimum is not attained.\qed

\section{The exact condition: proof of Theorem~\ref{exact}}

\subsection{No trap}
Critical points with $\rank Z<k$ are covered by Theorem~\ref{low}, and $\rank Z=k$ needs $n_l\ge k$ for all $l<L$. Let $\rank Z=k$ with row space $S$, and let $S$ be neither leading nor a trap. Put $\lambda=\smin(S)^2$. If $|Yd|^2>\lambda$ for a unit vector $d\in T\cap S^\perp$, use Corollary~\ref{cor}(b). Otherwise the maximum of $|Yd|^2$ over unit vectors $d\in T\cap S^\perp$ is $\lambda$, and it is attained at some $d$ with $w=Ad-\lambda d\ne0$. Since $d$ is a maximizer, the projection of $Ad$ onto $T\cap S^\perp$ is $\lambda d$. Since $Ad\in S^\perp$, this gives $w\in T^\perp$. Take a unit vector $v\in S$ with $Av=\lambda v$ and $B=v(d+sw)\tp$. Then
\[
\ip B{MB}=\lambda(1+s^2|w|^2)+s^2|w|^2\,v\tp Gv-\bigl(\lambda+2s|w|^2+s^2|Yw|^2\bigr)=-2s|w|^2+O(s^2),
\]
which is negative for small $s>0$. So $W$ is a strict saddle.

\subsection{A family of critical points at a trap}
Let $S$ be a trap, $\lambda=\smin(S)^2$, and let $n_l\ge k$ for all $l<L$. Choose $W_1,\dots,W_{L-1}$ such that $Z$ has rank $k$ and row space $S$: let $k$ rows of $W_1X$ form a basis of $S$ and let the others be $0$, and let the other $W_l$ pass these $k$ rows on. Put $W_L=YZ^+$. By Lemma~\ref{inv} this point is critical. Replace $W_1$ by $mW_1$ and $W_L$ by $W_L/m$ for $m>0$. The point stays critical with the same $S$ and the same value of $F$. The matrix $K$ does not change, and $G$ is multiplied by $m^2$. Write $M(m)$ for the operator~\eqref{M}.

Let $S_\lambda=\{v\in S:Av=\lambda v\}$ and $D=\{d\in T\cap S^\perp:Ad=\lambda d\}$. On $S_\lambda\otimes D$ the operator $M(m)$ is $0$. Let $\B$ be the orthogonal complement of $S_\lambda\otimes D$ in $S\otimes S^\perp$; $M(m)$ maps it to itself. Split $\B=\B_1\oplus\B_2$ with $\B_1=\B\cap(S\otimes(T\cap S^\perp))$ and $\B_2=S\otimes T^\perp$. On $\B_1$ the form of $M(m)$ is that of $A|_S\otimes I-I\otimes A'$, where $A'$ is the compression of $A$ to $T\cap S^\perp$. The eigenvalues of $A|_S$ are at least $\lambda$, with eigenspace $S_\lambda$ for $\lambda$. By~\eqref{trap} the eigenvalues of $A'$ are at most $\lambda$, with eigenspace $D$ for $\lambda$. So the form is positive definite on $\B_1$. The mixed terms between $\B_1$ and $\B_2$ do not depend on $m$, and on $\B_2$ the form is that of $m^2G\otimes I$ plus a fixed operator. So $M(m)$ is positive definite on $\B$ for large $m$.

For $m\to0$, $M(m)$ tends to $A|_S\otimes I-I\otimes A|_{S^\perp}$, which has a negative direction since $S$ is not leading. The form of $M(m)$ is non-decreasing in $m$. Let $m_0$ be the infimum of all $m$ for which $M(m)$ is positive definite on $\B$. Then $m_0>0$, and $M(m_0)$ is positive semidefinite and has a kernel vector $B\ne0$ in $\B$. Here $BP_{T^\perp}\ne0$, because the form is positive definite on $\B_1$. So $\ip B{M(m)B}$ is strictly increasing in $m$, and $M(m)$ has a negative eigenvalue for every $m<m_0$.

\subsection{The non-strict saddle}
At $m_0$ the Hessian of $F$ is positive semidefinite by Theorem~\ref{full}. The points with $m<m_0$ have the same value of $F$ and are strict saddles. So every neighbourhood of the point with $m=m_0$ contains points with a smaller value of $F$, and the point is not a local minimum.

\subsection{The local minimum}
Let $m>m_0$. Let $\G$ be the set of the subspaces $S'=(S\cap S_\lambda^\perp)\oplus S''$ with $S''\subset S_\lambda\oplus D$ and $\dim S''=\dim S_\lambda$. Each $S'\in\G$ is an invariant subspace of $T$, and $|Y(I-P_{S'})|^2=\tr A-\tr(AP_{S'})$ is the same for all of them. Let $C$ be the set of all $(W_1,\dots,W_L)$ near the point for which the row space of $Z$ is in $\G$ and $W_L=YZ^+$. By Lemma~\ref{inv} all points of $C$ are critical, and $F$ is constant on $C$.

\emph{$C$ is a manifold.} The derivative of the map from $(W_1,\dots,W_{L-1})$ to $Z$ is onto the $k\times N$ matrices with rows in $T$, since $A_1$ is onto and $W_1$ can be varied. So the map to the row space, a point of the Grassmannian of $k$-dimensional subspaces of $T$, is a submersion near the point. The set $\G$ is a submanifold of this Grassmannian. Its tangent space at $S$ consists of the linear maps $S\to T\cap S^\perp$ that vanish on $S\cap S_\lambda^\perp$ and map $S_\lambda$ to $D$. So $C$ is a manifold. Its tangent space consists of the $V$ for which
\begin{equation}\label{tan}
Z^+\Bigl(\sum_{l<L}A_lV_lZ^*_{l-1}\Bigr)P_{S^\perp}\in S_\lambda\otimes D,
\end{equation}
and $V_L$ is determined by the other $V_l$.

\emph{The kernel of the Hessian is the tangent space of $C$.} The Hessian vanishes on the tangent space of $C$, since all points of $C$ are critical. Conversely, let $V$ be in the kernel of the Hessian and take the minimizing $U$, so $Q(V,U)=0$. By the proof of Theorem~\ref{full}, $Q(V,U)\ge\frac12\ip B{M(m)B}\ge0$ with $B=Z^+U'$. So $\ip B{M(m)B}=0$, and $B\in S_\lambda\otimes D$ since $M(m)$ is positive definite on $\B$. Also equality holds in each minimization. The rows of $U'$ lie in $T$, so the hidden cost is $0$, all $a_l$ with $l<L$ vanish, and $U=\sum_{l<L}A_lV_lZ^*_{l-1}$. Hence $V$ satisfies~\eqref{tan}. Moreover $H$ is the unique minimizer, which determines $V_L$ from the other $V_l$. So the dimension of the kernel is at most that of $C$, and the two spaces are equal.

The Hessian is positive semidefinite, and its kernel is the tangent space of a manifold of critical points. So the Hessian is positive definite in the directions normal to $C$, and the point is a local minimum. Since $S$ is not leading and has dimension $k$, its value $\frac12|Y(I-P_S)|^2$ is larger than $\inf F$.\qed

\section{Two more examples}

In Example~\ref{small} the output at the critical points is $0$. This is not needed.

\begin{example}
Let $L=2$, widths $1,1,2$, $N=2$, $X=(1,0)$, $Y=\bigl(\begin{smallmatrix}1&0\\0&2\end{smallmatrix}\bigr)$, $W_1=m>0$ and $W_2=(1/m,0)\tp$. Here $T=S$ is the first axis, $\smin(S)=1$, and $d=e_2$ has $|Yd|=2$. With $K=1$ and $G=m^2$ we get $M=1+m^2-4$. All these points have $F=2$, and $\inf F=\frac12$. The point is a strict saddle for $m^2<3$, a non-strict saddle for $m^2=3$ and a local minimum that is not global for $m^2>3$.
\end{example}

The next example has whitened inputs, $XX\tp=I$, as many input as output dimensions, and a matrix $YX\tp$ of full rank.

\begin{example}
Let $L=2$, $k=1$, $N=3$ and
\[
X=\begin{pmatrix}1&0&0\\0&\frac14&\frac{\sqrt{15}}4\end{pmatrix},\quad
Y=\begin{pmatrix}1&0&0\\0&2&0\end{pmatrix},\quad W_1=(m,0),\quad W_2=(1/m,0)\tp .
\]
$S$ is the first axis, and $T\cap S^\perp$ is spanned by $d=(0,\frac14,\frac{\sqrt{15}}4)$ with $|Yd|^2=\frac14<1$. So $S$ is a trap. The space $T^\perp$ is spanned by $e=(0,\frac{\sqrt{15}}4,-\frac14)$, with $|Ye|^2=\frac{15}4$ and $d\tp Ae=\frac{\sqrt{15}}4$. In the basis $d,e$
\[
M=\begin{pmatrix}\frac34&-\frac{\sqrt{15}}4\\[2pt]-\frac{\sqrt{15}}4&m^2-\frac{11}4\end{pmatrix},
\]
which is positive semidefinite if and only if $m^2\ge4$. So the point with $m=2$ is a non-strict saddle, and every $m>2$ gives a local minimum that is not global.
\end{example}

\section{Formal verification and numerical checks}

Part of the paper is checked in Lean~4 (version 4.36.0-rc1, Mathlib revision \texttt{d875a8de}). The files are at \url{https://github.com/ssenge/LAIF} in the folder
\[\texttt{laif/predictive-coding-saddles/lean}.\] They use only the standard axioms of Lean. The formal statements work with the energy $E$ as a function of weights and activities, for every depth and all widths. Checked are
\begin{itemize}
\item the equivalence in Theorem~\ref{crit} for critical points of $E$, including that all hidden errors vanish;
\item for $R\ne0$ and $\rank Z<k$, a line along which $E$ falls at least like $t^2/2$, as in Theorem~\ref{low};
\item in Example~\ref{small}, the formula for $F$, the non-strict saddle at $m=1$ and the local minima for $m>1$.
\end{itemize}
Not formalized are the step from $E$ to $F$ in general (Lemma~\ref{schur}), the formula $F(W)=\frac12|R|^2$, Lemmas~\ref{inf} and~\ref{inv}, Corollary~\ref{cor}, Theorems~\ref{ae}, \ref{exact} and~\ref{full}, the infimum and the strict saddles $m<1$ in Example~\ref{small}, and the other examples. These have written proofs in this paper.

A script in the same repository compares the closed form of $F$ with a direct minimization over the activities, and the sign criterion of Theorem~\ref{full} with numerical Hessians at $120$ critical points of networks with two to four layers. It also checks $60$ critical points with $Y=CX$ that are not global minima, and the examples. The theorem numbers in its output are those of the file \texttt{proofs/PROOFS.md} in the same folder.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}